\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage{microtype,hyperref,fancyhdr}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}\newcommand{\pos}[1]{[#1]_+}
\title{Weighted Arithmetic Prediction Limits for Harmonic Modes\\under Initial Coordinate Budgets}
\author{Atsuo Sadahiro}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study worst-horizon minimax prediction of a scalar readout of energy-conserving harmonic modes from a budgeted subset of exact initial modal quadratures. An exact fixed-subset benchmark holds for arbitrary positive weights and frequencies in the unshifted model. The gain from knowing the horizon is an arithmetic gap plus an explicit odd-budget correction. For a complete primitive rank-one relation, a trial gap is decidable by finitely many scalar threshold tests with rational input. A three-mode family with two equal weights admits closed formulas at every budget throughout its positive weight range. We classify finite attainment of the full-torus benchmark, establish a two-sided inverse-margin first-attainment scale near critical weights, and bound the first continuous hitting time using discrete phase samples. For general supplied relation bases, rational enclosures of prescribed absolute accuracy exist, and algebraic weights give algebraic optima. We also derive a finite-window crossing rule and retain the weighted two-mode resonance profile and inverse-detuning threshold law. A partially detuned three-mode example distinguishes frozen-envelope saturation from actual recurrence. These results concern restricted coordinate information, not intrinsic unpredictability, general sensor placement, or experimental performance.
\end{abstract}

\noindent\textbf{Status.} This revision reintegrates the substantive mathematical results of the archived v1 \cite{v1} and adds the weighted extensions. It was reconstructed from the archived v1 PDF and the S11 source; the native v1 TeX has not been recovered. Priority, external review and formal verification remain open.
\section{Model and benchmarks}
Let $N\ge1$, $E>0$, $w_i>0$, and $\omega_i>0$. The initial energy-scaled vector $x=(Q_1,P_1,\dots,Q_N,P_N)$ satisfies $\|x\|^2\le2E$. The scalar observable is $b(t)\cdot x$ with modal coefficient pairs
\[
 b_i(t)=\sqrt{w_i}\bigl(\cos(\omega_i t),\sin(\omega_i t)\bigr),\qquad W=\sum_iw_i.
\]
The energy is conserved by the modal rotations; the energy scaling need not be canonical. A possible realization is a linear elastic resonator with access to its initial normal-mode quadratures and a future scalar readout. Such sensors may require nonlocal instrumentation. This differs from reconstructing the full trajectory or from time-dependent sensor scheduling \cite{vafaee}. The elementary phase geometry is related to classical Lissajous curves \cite{erb}. A sensor set $S$ of size $k$ reads the exact coordinates $P_S x$ once, at preparation. There is no noise, no adaptive choice based on data, and no general linear measurement. The estimator may depend on the horizon. The normalized squared minimax risk is
\[
 j_S(t)=(2E)^{-1}\inf_g\sup_{\|x\|^2\le2E}|b(t)\cdot x-g(P_Sx)|^2=\|(I-P_S)b(t)\|^2.
\]
Indeed, at each record $z$ the hidden vector fills a ball of radius $\sqrt{2E-\|z\|^2}$, whose image is an interval centered at $b(t)\cdot z$. The midpoint estimator is optimal and the largest radius occurs at $z=0$. This is standard information-radius reasoning (cf. \cite{foucart}). We use
\[
 B_k(T)=\max_{0\le t\le T}\min_{|S|=k} j_S(t),\quad
 F_k(T)=\min_{|S|=k}\max_{0\le t\le T} j_S(t),
\]
with $B_k,F_k$ defined by replacing each maximum over $[0,T]$ with a supremum over $t\ge0$. Thus $B_k\le F_k$. The finite sensor library ensures $F_k=\lim_{T\to\infty}F_k(T)$ (and the corresponding limit for $B_k$ follows directly). For an announced horizon the sensor choice can depend on the time, but not on the measurement values. For $B_k$ the chosen coordinates at that horizon are the $k$ largest squared coefficients. The fixed library for $F_k$ must be chosen before the horizon is announced. Arbitrary linear measurements would instead give zero scalar announced-horizon risk with one measurement, so the library is essential.
\section{Exact fixed-library benchmark}
Write $w_{(1)}\ge\cdots\ge w_{(N)}$ for descending weights.
\begin{theorem}[Fixed coordinate risk]\label{thm:fixed}
In the unshifted model, for all budgets $0\le k\le2N$,
\begin{equation} F_k=W-\sum_{i=1}^{\lfloor k/2\rfloor}w_{(i)}.\label{eq:fixed}\end{equation}
Frequencies may coincide. An attaining set measures the $\lfloor k/2\rfloor$ heaviest complete pairs and, for odd $k$, either coordinate of any remaining mode.
\end{theorem}
\begin{proof}
The indicated set gives the upper bound. For any competing set, a complete pair has residual zero, an unobserved pair residual $w_i$, and a single residual $w_i(1+\sigma_i\cos(2\omega_i t))/2$ with $\sigma_i=\pm1$. If two singles of the same frequency have opposite signs and weights $a\ge b$, replace them by observing the complete heavier pair and leaving the lighter unobserved. Old minus new residual is $(a-b)(1+\sigma\cos(2\omega t))/2\ge0$. Iterate; the lower bound for the modified set is also a lower bound for the original.

Let $p_0$ count complete pairs, $s$ count singles, $U$ be the sum of unobserved weights and $V$ the sum of single weights. Grouping the remaining singles by frequency gives
\[
 j(t)=U+V/2+\tfrac12\sum_{\lambda} A_\lambda\cos(\lambda t),
\]
where each group has only one sign and $\lambda=2\omega_i$. For $s=2r$, time averaging gives $\sup j\ge U+V/2$. The lightest $r$ single weights sum to at most $V/2$. Thus $\sup j$ is at least the residual of the complete pairs already measured and the $r$ heaviest single modes measured completely. The resulting $p_0+r$ complete pairs cannot have total weight greater than the globally heaviest $p_0+r$.

For $s=2r+1$, let $L$ be the largest single frequency, $u_{\min}$ the lightest single weight. Then $|A_L|\ge u_{\min}$. Choose $\phi=0$ or $\pi$ with $A_L\cos\phi=|A_L|$. On $t_m=(\phi+2\pi m)/L$, each lower-frequency exponential has zero Ces\`aro mean by the geometric sum, because $0<\lambda/L<1$. Hence $\sup j\ge U+(V+u_{\min})/2$. Sorting single weights $u_1\ge\cdots\ge u_{2r+1}$ gives $\sum_{i=r+1}^{2r+1}u_i-\sum_{i=1}^r u_i\le u_{2r+1}$. The same complete-pair comparison now applies to $p_0+r=\lfloor k/2\rfloor$. This proves the lower bound.
\end{proof}
\begin{proposition}[Phase-shift boundary]\label{prop:phase}
If $b_i(t)$ instead uses $\omega_it+\phi_i$, Eq.~\eqref{eq:fixed} holds for all even budgets, and for all budgets when frequencies are pairwise distinct. For repeated frequencies and independent shifts it can fail at odd budgets.
\end{proposition}
\begin{proof}
The constructive upper bound is unchanged. The even-budget time-average argument works without eliminating any singles. For pairwise distinct frequencies the largest-frequency single has full coefficient magnitude $w_i$, and the previous sampling argument works with a phase-adjusted, nonnegative initial sample time. For the counterexample take $N=3$, $w_i=1$, $\omega_i=\omega>0$, $\phi_i=0,\pi/3,2\pi/3$. Choosing one coordinate of the same type in each mode gives residual $3/2$, because $\sum_i e^{2\mathrm i\phi_i}=0$. Every three-coordinate set has time-average residual $3/2$, so $F_3=3/2<2$. More generally for common frequency, a fixed set has exact worst risk $U+V/2+|\sum_{\rm singles}\sigma_iw_i e^{2\mathrm i\phi_i}|/2$.
\end{proof}
\section{Weighted arithmetic gaps}
In the rest of the paper we return to the unshifted model. Let $v_i=w_i/2$, $c_i=|\cos(2\omega_i t)|$, and $Q_k(c)$ be the sum of the largest $k$ of $v_i(1\pm c_i)$, with $Q_k^0=Q_k(0)$. This function is coordinatewise nondecreasing for $c\in[0,1]^N$: a maximizing choice from a pair selects zero, both, or its larger member. Define $y_i=2\omega_i t/\pi\bmod1$ and the complete relation lattice $\Lambda=\{h\in\Z^N:h\cdot\omega=0\}$. The closure is $H=\{y\in\T^N:h\cdot y\in\Z\ (h\in\Lambda)\}$. Indeed time averages of characters converge to the Haar character moments on this connected subtorus (the lattice is saturated); approximation by trigonometric polynomials then gives density for positive times. With $d_i=\operatorname{dist}(y_i,1/2+\Z)$, $c_i=\sin(\pi d_i)$, put
\[
 \Delta_k=\min_{y\in H}(Q_k(c)-Q_k^0)\ge0,\qquad B_k=W-Q_k^0-\Delta_k.
\]
Subtorus minimization for general continuous objectives is an existing framework \cite{giri,jain}. For equal weights $w$ and $\ell=\min(k,2N-k)$, the gap is $(w/2)\min_H\sum_{i=1}^{\ell}c_{(i)}$. At $\ell=1$ it reduces to the ordinary half-point distance and hence to the classical Lonely Runner objective. The half-point belongs to $H$ exactly when all relation sums are even; in the equal-weight case this is equivalent to zero gap for every nontrivial budget. Parity and polyhedral formulations are prior baselines \cite{beck,beckev}. Explicitly, if $D(H)=\min_{y\in H}\max_i d_i$, then $\Delta_1=\Delta_{2N-1}=(w/2)\sin(\pi D(H))$. For positive primitive integer speeds $n_i$, the maximum loneliness $L(n)=\max_{u\in[0,1]}\min_i\operatorname{dist}(n_i u,\Z)$ obeys $D(H)=1/2-L(n)$, so $\Delta_1=(w/2)\cos(\pi L(n))$. For all nontrivial equal-weight budgets, $\Delta_1\le\Delta_k\le\ell\Delta_1$. The lower bound is pointwise; evaluate at a minimizer of the largest magnitude for the upper bound. For commensurate primitive speeds, the gap is zero exactly when all speeds are odd: all odd speeds force even relation sums, whereas an even and an odd entry furnish an odd-sum two-entry relation. The codimension-one relative-spectrum results of \cite{trakul} concern the set of minima of a fixed rational piecewise-affine function as the subtorus varies; our rational chord approximations instead certify one supplied relation torus for a generally nonlinear objective. Neither the relative-spectrum framework nor the ordinary Lonely Runner problem is claimed as a contribution here. 
\begin{corollary}[Actual gain]\label{cor:gain}
For $k=2p$, $F_k-B_k=\Delta_k$; for $k=2p+1$, $F_k-B_k=\Delta_k+w_{(p+1)}/2$.
\end{corollary}
\begin{proof}The balanced top-$k$ sum is $\sum_{i=1}^p w_{(i)}$ plus $w_{(p+1)}/2$ precisely at odd budgets. Use Theorem~\ref{thm:fixed}.\end{proof}
\subsection{Rank one: cap geometry and a finite scalar test}
Assume $\Lambda=\Z h$ for primitive $h\ne0$. If $\sum h_i$ is even, the gap vanishes. Otherwise the following cap criterion holds.
\begin{lemma}[Rank-one caps]\label{lem:cap}
Assume $\Lambda=\Z h$ with primitive $h$ of odd component sum. Given $C_i\in[0,1]$, there is a point of $H$ with $c_i\le C_i$ for all $i$ if and only if
\begin{equation}\sum_i |h_i|\arcsin C_i\ge\pi/2.\label{eq:cap}\end{equation}
\end{lemma}
\begin{proof}
Write $y_i=1/2+e_i$, $|e_i|\le1/2$. Since $h\cdot e$ is a half-integer, the weighted sum of $|e_i|$ is at least $1/2$. Conversely choose magnitudes $d_i\le\arcsin C_i/\pi$ with $\sum|h_i|d_i=1/2$, and set $e_i=-\operatorname{sgn}(h_i)d_i$ (zero for $h_i=0$). Then $h\cdot y$ is integer.
\end{proof}
The standard top-$k$ hinge identity \cite{ogry} is $Q_k(c)=\min_\tau(k\tau+\sum_{i,\pm}(v_i(1\pm c_i)-\tau)_+)$. Its pairwise expansion gives
\begin{align*}
 A(\tau)&=k\tau+2\sum_i(v_i-\tau)_+-Q_k^0\ge0,\quad q_i(\tau)=|v_i-\tau|,\\
 \Delta_k&=\min_{\substack{y\in H\\0\le\tau\le\max w_i}}\left[A(\tau)+\sum_i(v_ic_i-q_i(\tau))_+\right].
\end{align*}
Here and below $1\le k<2N$. The identity follows by placing $\tau$ between the $k$th and $(k+1)$th entries; the expansion is checked by the three possible positions relative to each pair.
\begin{theorem}[Finite rank-one decision]\label{thm:decision}
For odd relation sum and $g\ge0$, write $R=g-A(\tau)$. Then $\Delta_k\le g$ if and only if there are $\tau$ with $R\ge0$ and $i$ with $h_i\ne0$ such that
\begin{equation}\sum_j |h_j|\arcsin\left(\min\left\{1,\frac{q_j(\tau)+\mathbf1_{j=i}R}{v_j}\right\}\right)\ge\pi/2.\label{eq:trial}\end{equation}
Only finitely many $\tau$ need be tested, and they can be taken rational for rational weights and trial $g$.
\end{theorem}
\begin{proof}
Sufficiency is Lemma~\ref{lem:cap}: all excess hinge costs vanish except possibly $i$, where the cost is at most $R$. For necessity, fix a feasible $\tau$, let $m_i=|h_i|$, $b_i=\arcsin(\min(1,q_i/v_i))/\pi$ and $D=(1/2-\sum m_i b_i)_+$. If $D=0$, the free caps suffice. Otherwise each relevant $b_i<1/2$. Increase all free magnitudes to $b_i$, ignore $h_i=0$, and shrink positive excesses until $\sum_i m_i s_i=D$. These operations cannot increase cost. On this simplex, $s_i\le D/m_i\le 1/2-b_i$, since $m_i\ge1$ and $D\le1/2-m_i b_i$. The excess cost $\sum_i(v_i\sin(\pi(b_i+s_i))-q_i)$ over the relevant indices is concave and has a minimizing vertex. At a vertex only one index has positive excess. The resulting cost is at most $R$, giving \eqref{eq:trial}.

For each $i$, partition $[0,\max w_i]$ at all $v_j$; restrict each segment to $R\ge0$ and split again where a raw cap crosses 1. Each cap is affine or constant on the resulting closed interval. The left side of \eqref{eq:trial} is convex there, since $\arcsin$ is convex on $[0,1]$. Its maximum occurs at an endpoint, including singleton intervals. All endpoints are rational for rational input.
\end{proof}
\noindent\textbf{Exact rational decisions.} With rational caps, rotate a complex number successively by $\arcsin C_i$, repeated $|h_i|$ times. Each increment is in $[0,\pi/2]$; the first nonpositive real component detects reaching or passing $\pi/2$ before any wraparound. Signs of the real components are signs of real algebraic numbers, computable exactly. Rational bisection therefore gives any positive absolute precision, including an exact decision at $g=0$. No polynomial bit-complexity bound is asserted. An alternative check uses the vertices of the cap polytope $\{c\in[0,1]^N:Q_k(c)\le Q_k^0+g\}$, whose defining inequalities are all original $k$-entry sums. The convex angle sum attains its maximum at a vertex. This provides an independent optimization reduction, potentially exponential.

For equal weights and odd relation sum, the v1 sharp formula is
\[\Delta_k=\tfrac w2\min\left\{\sin\frac{\pi}{2\|h\|_\infty},\ \ell\sin\frac{\pi}{2\|h\|_1}\right\}.\]
To recover it, sort $m_i$ and $d_i$ decreasingly; rearrangement and shrinking give $\sum m_i d_i=1/2$. With $z_j=d_j-d_{j+1}$ and $C_j=\sum_{i\le j}m_i$, the constraint is $\sum C_jz_j=1/2$. The concave cost has a minimizing vertex with the first $j$ offsets $1/(2C_j)$. For $j\le\ell$, concavity gives $j\sin(\pi/(2j\|h\|_\infty))\ge\sin(\pi/(2\|h\|_\infty))$; for $j\ge\ell$ use $C_j\le\|h\|_1$. Both endpoint witnesses are realized by appropriate signs under the full rank-one assumption. For higher rank a single odd relation gives only a lower bound, not equality. In particular, for unit weights and $\omega=(1,\sqrt2,1+\sqrt2)$, the rank-one gaps at budgets $1,2,3,4,5$ are $(1/4,1/2,1/2,1/2,1/4)$, so the announced risks are $(9/4,3/2,1,1/2,1/4)$; no pair of frequencies has rational ratio.

\subsection{Joint relations and the equal-weight rational vertex formula}
\begin{proposition}[Dyadic example, retained from v1]\label{prop:dyadic}
For unit weights, frequencies proportional to $(1,2,4)$, and $k=2,4$, $\Delta_k=1/2$. The supremum of the individual odd-relation lower bounds in the rank-one formula above is $1/(2\sqrt2)$.
\end{proposition}
\begin{proof}
Set $X=|\cos(2\omega_1t)|$, $Y=|2X^2-1|$, $Z=|2Y^2-1|$. If $X\le1/2$ then $X+Y=1+X-2X^2\ge1$. If $X>1/2$ and $Y\le1/2$, then $Y+Z\ge1$ by the same argument. Otherwise $X+Y>1$. The sum of the two largest is at least one, attained at $X=Y=Z=1/2$. The relation lattice has basis $(2,-1,0),(0,2,-1)$: every relation $(a,b,c)$ has $a=-2b-4c$. No nonzero relation has infinity norm one, since the largest selected power of two exceeds the sum of the smaller powers. The single-relation bound is thus at most $(1/2)\sin(\pi/4)$; $(2,-1,0)$ attains it at $\ell=2$ since $2\sin(\pi/6)=1$. This compares lower bounds, not an additive law for relations.
\end{proof}
\begin{proposition}[Exact finite rational candidates, equal weights]\label{prop:vertices}
Let $H_0\in\Z^{r\times N}$ have rows forming a full basis of $\Lambda$. For each $z\in\Z^r$ with
\[\sum_i\min(0,(H_0)_{ji})\le z_j\le\sum_i\max(0,(H_0)_{ji}),\]
solve $H_0 e=z-H_0\mathbf1/2$ together with any $N-r$ equations drawn from $e_i=0$, $e_i=\pm1/2$, $e_i=\pm e_j$ ($i<j$). Retain full-rank solutions in $[-1/2,1/2]^N$. The resulting finite set $V$ is nonempty and
\[\Delta_k=(w/2)\min_{e\in V}\sum_{i=1}^{\ell}\sin(\pi |e|_{(i)}).\]
Here the absolute offsets are ordered decreasingly. The rank-zero case uses an empty relation system.
\end{proposition}
\begin{proof}
The bounded integer ranges follow by writing $y=e+\mathbf1/2$ in the unit cube. Partition the offset cube by sign and absolute-order hyperplanes. On each closed sign/order cell, the selected sine sum is concave, because the arguments are affine in $[0,\pi/2]$. Intersecting each cell with the relation equations gives a compact polytope, possibly lower-dimensional. A minimum occurs at a vertex. At a vertex the relation rows and active boundary normals span $\R^N$, since a common nonzero null vector would give a feasible two-sided displacement. Select $N-r$ independent boundary normals extending the relation rows. Conversely, every retained solution belongs to the supplied relation torus. All systems are rational; the minimum of finitely many rational-angle sine values can be enclosed by rational arithmetic. No equality of arbitrary real inputs or efficient complexity bound is assumed.
\end{proof}

\section{A complete three-mode weight family}
Take $\omega=(1,\sqrt2,1+\sqrt2)$, $v=(1,1,a)$, $a>0$, so the complete relation is $(1,1,-1)$. Define
\[
 a_\pm=1\pm1/\sqrt2,\quad x=\frac{\sqrt{1+8a}+1}{4a},\quad y=\frac{\sqrt{1+8a}-1}{4a}.
\]
\begin{theorem}[All positive weights in the family]\label{thm:family}
For $0<a\le1$ and $a\ge1$ respectively, the gaps are
\begin{center}
\begin{tabular}{c@{\quad}ll}\toprule
$k$&$0<a\le1$&$a\ge1$\\\midrule
1&$[1-1/(2a)]_+$&$[2-a-1/(2a)]_+$\\
2&$[2a-1]_+$&$2[2-a-1/(2a)]_+$\\
3&$[2a-1]_+$&$\sqrt{1-(a-1)^2}$ if $a\le a_+$; $x$ otherwise\\
4&$[2a-1]_+$&$2y$\\
5&$[y+a-1]_+$&$y$\\\bottomrule
\end{tabular}
\end{center}
The positive-budget sets in successive intervals $(0,a_-]$, $(a_-,1/2]$, $(1/2,a_+)$, $[a_+,\infty)$ are $\varnothing$, $\{5\}$, $\{1,2,3,4,5\}$, and $\{3,4,5\}$. Every gap is continuous and has its unique global maximum at $a=1$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:cap} and monotonicity, a trial $g$ is feasible iff the maximum of $S(c)=\arcsin c_1+\arcsin c_2+\arcsin c_3$ on the cap polytope is at least $\pi/2$. Put $t=ac_3$, $b=|1-a|$, $C=b+g$, always including $0\le c_i\le1$, $0\le t\le a$. Enumerating how many entries from each pair are selected gives the following additional constraints (the individual $c_i$ bounds below refer to $i=1,2$):
\begin{center}
\begin{tabular}{cll}\toprule
$k$ & $a\le1$ & $a\ge1$\\\midrule
1 & $c_i\le g,\ t\le C$ & $c_i\le C,\ t\le g$\\
2 & $c_1+c_2\le g,\ c_i+t\le C$ & $c_1+c_2\le2b+g,\ c_i+t\le C$\\
3 & $c_i\le g,\ c_1+c_2+t\le C$ & same\\
4 & $c_1+c_2\le2b+g,\ c_i+t\le C$ & $c_1+c_2\le g,\ c_i+t\le C$\\
5 & $c_i\le C,\ t\le g$ & $c_i\le g,\ t\le C$\\\bottomrule
\end{tabular}
\end{center}
For $k=2$, use either a complete pair or two upper entries; for $k=4$ use the complementary two lower entries. For $k=3$, the relevant maximal sums are a heaviest complete pair plus a unit upper entry, or all three upper entries. This yields the table; the extreme budgets use the largest or smallest entry. The balanced sums are $(1,2,3,4,4+a)$ when $a\le1$, and $(a,2a,2a+1,2a+2,2a+3)$ otherwise.

We use two elementary vertex lists for the middle even budgets. With the sum bound $g$ and individual $c_i+t\le C$, the maximal angle occurs among
\begin{equation}\label{eq:typeI}(g,0,b/a),\quad (g/2,g/2,(b+g/2)/a),\quad (0,0,C/a),\end{equation}
provided $g\le1$, $C\le a$. With the sum bound $2b+g$, the list is
\begin{equation}\label{eq:typeII}(C,b,0),\quad (b+g/2,b+g/2,g/(2a)),\quad (0,0,C/a),\end{equation}
provided $C\le\min(1,a)$. For fixed $t$ the maximal pair of unit caps saturates the sum bound if possible, concentrating on one coordinate by convexity, or saturates both individual caps. In the first list the change points are $t=b,b+g/2,C$ (the endpoint zero is dominated by $b$); in the second they are $0,g/2,C$. Between points the maximal angle is convex in $t$. Permutations of the first two coordinates have the same angle. These lists also hold at collapsed intervals. For two nonzero caps the angle is at most $\pi/2$ iff their squared sum is at most one. For equal first two caps $z\le1/\sqrt2$ the test is $c_3\le1-2z^2$.

\emph{Light side.} For $a\le1/2$, $(0,0,1)$ gives zero gap for $k\le4$. For $1/2<a\le1$ put $G=2a-1$, so $b+G=a$. At $k=1$ the trial $g=d=1-1/(2a)$ yields the maximal cap $(d,d,(b+d)/a)$, with $(b+d)/a=1-2d^2$; every smaller trial strictly reduces its angle. At $k=2$, use \eqref{eq:typeI} at $g=G$: the last vertex has angle $\pi/2$, and the first two have angle at most $\pi/2$ since
\[
 1-G^2-(b/a)^2=b(4a^3-b)/a^2\ge0,\quad
 1-2(G/2)^2-(b+G/2)/a=b(4a^2-1)/(2a)\ge0.
\]
At $k=4$, use \eqref{eq:typeII} at $G$: the first vertex is $(a,b,0)$, the second $(1/2,1/2,1-1/(2a))$, and the last $(0,0,1)$. All angles are at most $\pi/2$, with equality at the last. Both lists strictly decrease in angle at every smaller trial.

At $k=3$, the maximal angle at $G$ occurs on the upper graph $c_3=(a-c_1-c_2)/a$ over $[0,G]^2$ cut by $c_1+c_2\le a$. Its vertices, up to exchange, give $(0,0,1)$, $(G,0,b/a)$, and either $(G,G,(b-G)/a)$ for $G\le b$ or $(G,b,0)$ for $G\ge b$. The second passes the preceding squared test. For the third in the first branch, $G\le1/3$ and $1-2G^2-(b-G)/a=2b(4a^2-1)/a\ge0$. In the second branch $G^2+b^2-1=(5a-1)(a-1)\le0$. Thus the maximum angle is $\pi/2$. At any smaller trial each point is strictly dominated by its increase to the upper graph at $G$, proving the strict lower exclusion. At $k=5$, zero is feasible iff $b\ge1/\sqrt2$. Otherwise $y>b$ by the identity $2ay^2+y-1=0$ and evaluation at $b$. At $g=y-b$, the maximal cap $(y,y,g/a)$ has $g/a=1-2y^2$, proving the claimed root with strict exclusion at smaller $g$.

\emph{Heavy side.} If $b\ge1/\sqrt2$, $(1/\sqrt2,1/\sqrt2,0)$ gives zero for $k=1,2$. Otherwise let $z=1-1/(2a)$, $d=z-b>0$. At $k=1$, the trial $d$ yields $(z,z,d/a)$ and $d/a=1-2z^2$. At $k=2$, \eqref{eq:typeII} at $2d$ has this equality vertex; the first vertex satisfies $1-(b+2d)^2-b^2=b^2(1-2b^2)/a^2\ge0$, and the last angle is at most $\pi/2$. Smaller trials strictly reduce all candidate angles. At $k=5$, the maximal caps at $g=y$ are $(y,y,(b+y)/a)$ with $(b+y)/a=1-2y^2$; $1/(2a)\le y\le1/2$ follows by evaluating its quadratic. At $k=4$, \eqref{eq:typeI} at $2y$ contains that same equality vertex; the first has squared sum $(2y)^2+(b/a)^2=1-2y/a+1/a^2\le1$, and the last angle is at most $\pi/2$. Smaller trials are excluded strictly as before.

For $k=3$ and $b\le1/\sqrt2$, set $g_*=\sqrt{1-b^2}\ge b$. On the upper graph $c_3=(b+g_*-c_1-c_2)/a$ the projected square is cut by its sum bound. The relevant vertices (up to exchange) are $(0,0,C/a)$, $(g_*,0,b/a)$, $(g_*,b,0)$. All angles are at most $\pi/2$, with equality at the last. For $b\ge1/\sqrt2$, take $g_*=x\le b$, using $2ax^2-x-1=0$. The full square gives the first two vertices and $(x,x,(b-x)/a)$, with $(b-x)/a=1-2x^2$. The middle one has angle less than $\pi/2$ because $a(1-\sqrt{1-x^2})\le ax^2=(1+x)/2<1$. Both branches have $C\le a$ and the same strict upper-graph domination excludes every smaller trial. The formulas agree at the boundaries. The positivity regions follow by substitution, and monotonicity toward the maximum at $1$ follows from the displayed functions (for the light $k=5$ positive branch $y'=-2y^2/(4ay+1)>-1$). This completes the proof.
\end{proof}
The gap curves are continuous with changes of differentiability at $a_-,1/2,1,a_+$, depending on the budget. This is a change of active constraints, not a thermodynamic transition. It is the unnormalized arithmetic gap, not the absolute error or a total-weight-normalized gap, that is maximized at $a=1$.

\subsection{Finite attainment in the three-mode family}
The preceding formulas describe the orbit closure, not necessarily an actual finite time. Here ``attainment'' refers specifically to the full-torus benchmark $W-Q_k^0$, not to attainment of a smaller infinite-horizon optimum.
\begin{corollary}[Finite full-torus attainment]\label{cor:familyfinite}
In the family of Theorem~\ref{thm:family}, for $k=1,\ldots,5$, a finite $T$ with $B_k(T)=W-Q_k^0$ exists precisely as follows:
\[
\begin{array}{c|ccccc}
 k&1&2&3&4&5\\\hline
 \text{condition}&a>a_+&a>a_+&\text{never}&0<a<1/2&0<a<a_-
\end{array}
\]
All three critical boundaries are excluded for the corresponding budgets.
\end{corollary}
\begin{proof}
Here is a direct proof independent of the preceding gap formulas. Write $Y_i=2\omega_i t/\pi$, $r=1/\sqrt2$, $\alpha=\sqrt2-1$, $Y_1=\alpha Y_3$, $Y_2=\sqrt2 Y_1$, $Y_3=Y_1+Y_2$, and $c_i=|\cos(\pi Y_i)|$. Put $m=\max(c_1,c_2)$ and $z=c_3$. Both unit-mode magnitudes cannot vanish at any actual time, since at positive time this would require $Y_1,Y_2$ both rational. At zero all magnitudes are one. The half-point relation implies $\sum_i\arcsin c_i\ge\pi/2$ (sum of the three absolute signed half-point offsets is at least $1/2$). Since $2\arcsin m+\arcsin z\ge\pi/2$, monotonicity and the half-angle identity give
\begin{equation}\label{eq:necessaryspread}m\ge r\sqrt{1-z}.\end{equation}
For $a\le1$, equality of the top-$k$ sum with its balanced value for $k=1,2,3$ forces $c_1=c_2=0$: compare the largest one, two, or three entries among the four unit-mode entries alone. For $k=4$ the top-four sum equals four iff the larger third-mode coefficient is at most the smallest unit-mode coefficient, that is $m+a(1+z)\le1$. For $k=5$, equality holds iff the smallest coefficient is $a$, requiring $z=0$ and $m\le1-a$. For $a\ge1$, the $k=1$ condition is $z=0$, $m\le a-1$; for $k=2$ it is $m+az\le a-1$ (both third-mode entries must be at least every unit-mode entry). For $k=3,4$, the third complete pair together with the largest one or two unit-mode entries gives a lower bound forcing $c_1=c_2=0$ at equality. For $k=5$ the smallest coefficient must be one, which also forces $c_1=c_2=0$. These statements agree at $a=1$.

At $Y_3=n+1/2$, $n\ge0$ integer, $z=0$ and the unit-mode magnitudes are $|\cos(\pi\alpha(n+1/2))|$ and $|\sin(\pi\alpha(n+1/2))|$. Their maximum is at least $r$, and equality would require $\alpha(n+1/2)$ rational modulo one, impossible. Irrational rotation density yields samples with maximum arbitrarily close to $r$. Thus the $k=1$ heavy and $k=5$ light thresholds follow directly. For heavy $k=2$, \eqref{eq:necessaryspread} and $\sqrt{1-z}\ge1-z$ give $m+az\ge r+(a-r)z$. If $a-1<r$ this excludes equality; if $a-1=r$ it forces $z=0$ and $m=r$, already excluded. For $a-1>r$, the same half-integer samples give attainment. For light $k=4$, if $a\ge1/2$ then $1-a(1+z)\le (1-z)/2$, which together with \eqref{eq:necessaryspread} forces $z=1$ and $m=0$ or is impossible. If $a<1/2$, take positive integer samples $Y_3=n$. Then $z=1$ and $c_1=c_2=|\cos(\pi\alpha n)|$, arbitrarily small by density. The condition $m\le1-2a$ is attained. This proves the classification without using the values of the positive gaps.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Comparison of zero infinite-horizon gap and finite benchmark attainment. The thresholds are $a_\pm=1\pm1/\sqrt2$. F: finite attainment; A: zero gap but no finite attainment; P: positive gap.}
\label{tab:attainmentdiagram}
\begin{tabular}{lccccc}\toprule
Weight region & $k=1$ & $2$ & $3$ & $4$ & $5$\\\midrule
$0<a<a_-$ & A&A&A&\textbf{F}&\textbf{F}\\
$a=a_-$ & A&A&A&\textbf{F}&A\\
$a_-<a<1/2$ & A&A&A&\textbf{F}&P\\
$a=1/2$ & A&A&A&A&P\\
$1/2<a<a_+$ & P&P&P&P&P\\
$a=a_+$ & A&A&P&P&P\\
$a>a_+$ & \textbf{F}&\textbf{F}&P&P&P\\\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Critical first-attainment scale]\label{thm:hitting}
For the finite-attainment regimes of Corollary~\ref{cor:familyfinite}, let $T_k^*(a)$ be the first time of full-torus benchmark attainment and put $L=\pi/[2(1+\sqrt2)]$. Define the positive margin
\[
\delta=\begin{cases}a-a_+,& k=1,2,\\1-2a,& k=4,\\a_--a,& k=5.\end{cases}
\]
For $0<\delta\le1/32$,
\begin{equation}\label{eq:hitting}
\frac{L}{256\delta}\le T_k^*(a)<\frac{15L}{\delta}.
\end{equation}
The upper bound $15L/\min(1,\delta)$ holds throughout the corresponding finite-attainment regime. In particular $T_k^*(a)=\Theta(\delta^{-1})$ on approach to the corresponding critical weight from the attainment side. The constants are sufficient, not asserted optimal.
\end{theorem}
\begin{proof}
Use the direct conditions and notation of the previous proof; $t=LY_3$. The first time exists because the attainment set is nonempty and closed. We give a constructive upper bound and a lower bound valid for every actual attaining time, not merely the integer or half-integer sample times.

\emph{Upper bound.} The rational approximants to $\alpha$ starting at $p/q=0/1,1/2$ obey the recurrence $(p_{j+1},q_{j+1})=2(p_j,q_j)+(p_{j-1},q_{j-1})$. Consecutive determinants are $\pm1$ and $p_j^2+2p_jq_j-q_j^2=\pm1$ by induction. Thus the approximants are reduced, $q_{j+1}<3q_j$, and $|\alpha-p_j/q_j|<1/q_j^2$ by factoring the norm polynomial. Put $d=\min(1,\delta)$ and take the first $q\ge5/d$, so $q<15/d$. For either shift $s=0,1/2$, the $q$ rational phases $(n+s)p/q$ ($0\le n<q$) form an equally spaced shifted grid modulo one. Any target has a grid point within $1/(2q)$, and changing $p/q$ to $\alpha$ adds less than $1/q$ since $n+s<q$. At $s=0$ choose target $1/2$; at $s=1/2$ choose $1/4$. The magnitude cap is then below $3\pi/(2q)<5/q\le d$ for $k=4$, or below $r+d$ for $k=1,2,5$, by the Lipschitz bound of cosine and sine. These caps meet the direct conditions. The sample time is $L(n+s)<15L/d$.

\emph{Lower bound.} The same norm polynomial implies $|\alpha-p/q|\ge1/(4q^2)$ for every integer $p$ and $q\ge1$: if the distance is at most one then $|p/q+\alpha+2|\le2\alpha+3<4$, while distances larger than one are immediate. In particular, for $s=1/2$ and $n\ge0$, the distance from $(n+s)\alpha$ to $1/4+(1/2)\Z$ is at least $1/[64(n+s)]$ (take denominator $4(n+s)$ in the norm bound). For positive integer $n$, its distance from $n\alpha$ to $1/2+\Z$ is at least $1/(16n)$.

At a half-integer sample the maximum of the two unit magnitudes is $\cos(\pi/4-\pi e)$, where $e$ is the distance to the quarter targets and $0\le e\le1/4$. By concavity it is at least $r+4(1-r)e\ge r+e$. For $k=1,5$, attainment forces such a sample and $m\le r+\delta$; hence $Y_3\ge1/(64\delta)$.

For $k=2$, the direct condition and \eqref{eq:necessaryspread} imply $(a-r)z\le\delta$, so $z\le\delta$. The distance of $Y_3$ to the nearest half-integer $n+1/2$ is at most $\delta/2$ by the sine chord bound. Since $Y_1=\alpha Y_3$ and the two sample magnitudes have the cosine/sine representation, the sample maximum is at most $r+2\delta$: indeed $m\le r+\delta$ and the change in each unit-mode magnitude is at most $\pi\alpha\delta/2$ for the first and $\pi(1-\alpha)\delta/2$ for the second, both at most $\delta$ (use $\alpha<1/2$, $1-\alpha<3/5$, and $\pi<22/7$). The quarter-target distance is at most $2\delta$, so $n+1/2\ge1/(128\delta)$ and $Y_3\ge1/(128\delta)-\delta/2\ge1/(256\delta)$ in the stated range.

For $k=4$, put $u=1-z$. Its condition gives $r\sqrt u\le m\le\delta+au$, hence $(r-a)\sqrt u\le\delta$ because $u\le\sqrt u$. Since $r-a>1/5$, $\sqrt u\le5\delta$. Consequently $m\le\delta+25\delta^2/2\le2\delta$. The distance from $Y_3$ to the nearest integer $n\ge0$ is at most $\sqrt{u/2}\le4\delta$, by $1-\cos(\pi e)\ge2e^2$ for $0\le e\le1/2$. At the integer sample, the common unit magnitude is at most $2\delta+4\pi\alpha\delta\le8\delta$ by Lipschitz continuity of the first unit-mode magnitude ($\pi\alpha<3/2$). Thus $n\ne0$ and the distance of $n\alpha$ to the half target is at most $4\delta$. The norm bound yields $n\ge1/(64\delta)$ and $Y_3\ge1/(64\delta)-4\delta\ge1/(128\delta)$. This establishes the common lower constant in \eqref{eq:hitting}.
\end{proof}
The use of irrational rotations, rational approximants and inhomogeneous shrinking targets is classical (see, e.g., \cite{kim,paudel}). The specific content here is the reduction of these sensor-budget conditions to different phase targets and the resulting two-sided scale for first attainment in continuous time. It does not assert a leading coefficient or a rate for general real frequency vectors.

\begin{proposition}[Projection to attaining samples near criticality]\label{prop:projection}
Use the margin $\delta$ and scale $L$ of Theorem~\ref{thm:hitting}, with $0<\delta\le1/32$. Set $\alpha=\sqrt2-1$ and $r=1/\sqrt2$. Define the first qualifying samples
\begin{align*}
 y_H(\delta)&=\min\{n+1/2:n\in\Z_{\ge0},\ \max(|\cos(\pi\alpha(n+1/2))|,|\sin(\pi\alpha(n+1/2))|)\le r+\delta\},\\
 y_I(\delta)&=\min\{n:n\in\Z_{\ge0},\ |\cos(\pi\alpha n)|\le\delta\}.
\end{align*}
Both sets are nonempty by the constructive upper bound. At the corresponding weights for each budget,
\begin{align*}
 T_1^*/L&=T_5^*/L=y_H(\delta),\\
 y_H(\delta)-\delta/2&\le T_2^*/L\le y_H(\delta),\\
 y_I(\delta)-4\delta&\le T_4^*/L\le y_I(\delta).
\end{align*}
In the first equality, $a=a_++\delta$ for budget one and $a=a_--\delta$ for budget five. In particular, the lower bound in Theorem~\ref{thm:hitting} may be strengthened to $L/(128\delta)$ for all four budgets in this range. These brackets do not assert an exact continuous first time for budgets two and four.
\end{proposition}
\begin{proof}
Write $y=Y_3$, and use the direct attainment conditions in Corollary~\ref{cor:familyfinite}. For budgets one and five every attaining time is necessarily a half-integer sample, with the identical cap $r+\delta$. For budget two, the previous proof gives $z\le\delta$ and $|y-h|\le z/2$ at any hit, where $h$ is the nearest nonnegative half-integer. Both unit magnitudes are Lipschitz in $y$ with constant at most $\pi(1-\alpha)$. Thus
\[
 m(h)\le m(y)+\tfrac12\pi(1-\alpha)z\le m(y)+az\le a-1,
\]
since $\pi(1-\alpha)/2<1<a$. Hence $h$ itself attains, and $y\ge y_H-\delta/2$. At $y_H$ the budget-two condition holds, giving the upper bracket.

For budget four, the previous proof shows $m(y)\le2\delta$ and $|y-n|\le4\delta$ at a hit, where $n$ is the nearest integer. Put $e=y-n$, $x=\pi\alpha n$, and $\beta=1-\alpha$. The unit magnitudes at $y$ are $|\cos(x+\pi\alpha e)|$ and $|\cos(x-\pi\beta e)|$. The two angles bound an interval containing $x$ and of length $\pi|e|$. Throughout that interval, Lipschitz continuity gives $|\cos|\le 2\delta+4\pi\delta\le 1/16+\pi/8<1/2$. Consequently the derivative of cosine has constant sign and magnitude greater than $1/2$ throughout the interval. Choose the endpoint on the side of $x$ along which the signed cosine moves away from zero (if $\cos x=0$, either direction works). The distance to that endpoint is at least $\pi\alpha|e|$, because $0<\alpha<1-\alpha$. The absolute cosine there is therefore at least $|\cos x|+\pi\alpha|e|/2$. Hence $m(y)\ge m(n)+\pi\alpha|e|/2$. Also $z=\cos(\pi e)$ and
\[
 a(1-z)\le \pi^2 e^2/4\le (\pi^2/32)|e|\le(\pi\alpha/2)|e|.
\]
Here $a<1/2$, $|e|\le1/8$, and $\pi/16<\alpha$. It follows that $m(n)+2a\le m(y)+a(1+z)\le1$, so $n$ itself attains. Every actual hit therefore obeys $y\ge y_I-4\delta$, and $y_I$ provides the upper bracket.

The norm lower bound and sine/cosine chord inequalities in the previous proof imply $y_H\ge1/(64\delta)$ and $y_I\ge1/(8\delta)$: at the integer sample, the target distance is at most $\delta/2$ and at least $1/(16y_I)$. Substitution into the brackets gives the common bound $L/(128\delta)$ for $\delta\le1/32$. This also gives a finite sample-enumeration procedure using the known upper cutoff $15/\delta$, provided the sample comparisons can be decided. The interval implementation in the archive certifies selected strict comparisons and fails closed on undecided equality; no exact-real comparison oracle for arbitrary inputs is claimed.
\end{proof}

\paragraph{Certified sample examples.} Table~\ref{tab:samples} gives representative first qualifying samples for Proposition~\ref{prop:projection}. The S16 audit checks these and additional margins by the independent squared-magnitude identity $m(h)^2=(1+|\cos(2\pi\alpha h)|)/2$ at half-integer $h$. At the same margin the budgets one and five refer to different weights. For budgets two and four the table gives upper endpoints, not exact continuous first times; the lower endpoints are as in the proposition. All earlier samples are excluded by outward rational inequalities.
\begin{table}[htbp]
\centering\small
\caption{First qualifying samples in units of $L$ at selected positive margins.}
\label{tab:samples}
\begin{tabular}{rcc}\toprule
$\delta$ & $y_H$ & $y_I$\\\midrule
$1/32$ & $23/2$ & $35$\\
$1/128$ & $35/2$ & $204$\\
$1/512$ & $373/2$ & $204$\\
$1/1024$ & $781/2$ & $1189$\\
$1/2048$ & $1189/2$ & $1189$\\
$1/4096$ & $1189/2$ & $1189$\\\bottomrule
\end{tabular}
\end{table}

\section{General relation lattices: certification and algebraicity}
\begin{theorem}[Rational enclosures]\label{thm:enclosure}
Given a full integer relation basis and positive rational weights, one can compute rational bounds on $\Delta_k$ to any specified positive absolute accuracy. With $m$ equal subdivisions of $[0,1/2]$, choose nonnegative rational lower chord node values $l_j$ satisfying $0\le l_j\le\sin(\pi j/(2m))$ and $\sin(\pi j/(2m))-l_j\le\delta_m$. These give an interval of width at most
\[
 V_\ell\bigl(\delta_m+5/(16m^2)\bigr),\qquad
 V_\ell=\sum_{i=1}^{\ell}v_{(i)},\quad \ell=\min(k,2N-k).
\]
\end{theorem}
\begin{proof}
Choose an integer matrix $A$ whose columns span the real kernel of the relation matrix. Its torus image $Ap\bmod1$, $p\in[0,1]^d$, is the full connected relation torus: any real kernel point is in its image after reducing the column coordinates modulo one. The image is connected, with the given annihilator. On cells obtained by $A_i p=j/(2m)$, each folded offset lies in a single chord interval. The chord interpolation $f$ satisfies $0\le f(d)\le\sin(\pi d)$ by the nonnegative lower nodes and concavity, and the uniform difference is at most $\delta_m+5/(16m^2)$ by the bound $|\sin''(\pi d)|<10$. The top-$k$ difference under a coordinatewise spread increase is at most the sum of the largest $\ell$ weighted changes: use a maximizing subset at the larger spread, and only singly selected pairs change, at most $\ell$. Thus the surrogate gap lower bound $L$ differs from the true optimum by at most the stated uniform error. On each cell the coefficients are affine; the hinge identity gives a rational linear program (or one may split into all order cells and enumerate vertices). There are finitely many cells, including their boundaries, since $p$ is bounded. The exact minimum $L$ over the cells and $L+$ the uniform error enclose $\Delta_k$. Rational sine node bounds with $\delta_m\le m^{-2}$ can be obtained by convergent series with rational bounds on $\pi$. Hence any accuracy is attainable.
\end{proof}
\begin{proposition}[Algebraicity]\label{prop:alg}
For positive real algebraic weights and a supplied full relation basis, every $\Delta_k$ and $B_k$ is real algebraic.
\end{proposition}
\begin{proof}
Use unit complex variables $z_i=e^{2\pi\mathrm i y_i}$, imposing $|z_i|^2=1$ and the relation products $\prod z_i^{h_i}=1$ (negative exponents use conjugates). These are polynomial equations in real and imaginary coordinates. The magnitude variables satisfy $2c_i^2=1+\Re z_i$, $c_i\ge0$. The top-$k$ objective is the maximum of finitely many algebraic-coefficient affine functions of $c$, expressible by polynomial inequalities. Its compact domain gives an attained minimum. Projection of semialgebraic sets over the real algebraic numbers (real closed field quantifier elimination) shows that the set of feasible trial values has an algebraic endpoint. This is an existence and exact-computability statement, not an implemented generic quantifier-elimination solver or a radical formula.
\end{proof}
The archive has finite rational LP and primal/dual certificate implementations, tested up to dimension four. No complexity guarantee is given; the linear programming formulation itself is standard \cite{ogry}. A complete relation basis must be supplied, not inferred from noisy real frequencies. An incomplete basis gives a relaxation only.
\section{Finite windows and known detuning}
\begin{theorem}[Crossing times]\label{thm:window}
For arbitrary positive weights and frequencies, $B_k(T)$ is attained at $0$, $T$, or a crossing of two nonidentically equal functions $v_i(1\pm\cos(2\omega_i t))$ in $[0,T]$.
\end{theorem}
\begin{proof}
There are finitely many crossings, because nonzero analytic differences have isolated zeros on a compact interval in their domain of analyticity. On each order cell, the chosen set is fixed, with consistent tie breaking for identical functions. A singly selected pair leaves $v_i(1-|\cos(2\omega_it)|)$, which is convex on the cell, since the absolute cosine has constant sign branch and second derivative $-4\omega_i^2|\cos(2\omega_it)|$. Complete and unobserved pairs contribute constants. The convex residual attains a maximum at a cell endpoint.
\end{proof}
If $\omega_i=n_i\omega_0$ with positive integers $n_i$, put $z=\cos(2\omega_0t)$. Every coefficient is $v_i(1\pm T_{n_i}(z))$ using Chebyshev polynomials. Crossing equations are polynomial; rational weights and rational or algebraic window endpoints in $z$ permit exact root isolation and enclosures. A window reaching $\pi/(2\omega_0)$ covers $[-1,1]$ in $z$ and suffices for the infinite-horizon fixed and announced values. The implemented rational endpoint case is narrower than the theoretical algebraic formulation.

\subsection{Explicit equal-weight candidate times and exact balance}
For equal weights the crossing rule simplifies to the following arithmetic progressions (intersected with $[0,T]$), in addition to the endpoints:
\begin{align*}
 &\{(2j+1)\pi/(4\omega_i):j\ge0\},\\
 &\{j\pi/(2(\omega_i+\omega_l)):j\ge0,\ i<l\},\\
 &\{j\pi/(2|\omega_i-\omega_l|):j\ge0,\ i<l,\ \omega_i\ne\omega_l\}.
\end{align*}
Indeed, a cosine sign change is a zero of that cosine; magnitude crossings satisfy equality of squared cosines and hence the sum or difference angle is a multiple of $\pi$. Identical frequencies may be tied. On every open time cell the ordered absolute-cosine sum is concave, and the selected residual is convex. The number of candidates before removing duplicates is at most
\[2+\sum_i(1+2\omega_i T/\pi)+\sum_{i<l}\bigl(2+2T(\omega_i+\omega_l+|\omega_i-\omega_l|)/\pi\bigr).\]
This counts evaluations, not bit complexity. For commensurate integer speeds the phase-rescaled candidates are rational when the window endpoint is rational in the rescaled phase.
\begin{corollary}[Finite balance for equal weights]\label{cor:finitebalance}
For equal positive weights and any nontrivial budget, the full-torus benchmark $W-Q_k^0$ is attained at a finite horizon iff $\omega_i=\omega_0 n_i$ with positive primitive integer speeds $n_i$ all odd. In that case the first attainment time for every such budget is $\pi/(4\omega_0)$.
\end{corollary}
\begin{proof}
The ordered magnitude sum is zero iff every cosine vanishes. At a simultaneous zero the quantities $4\omega_i t/\pi$ are all odd integers, so their ratios are rational and dividing by their common (odd) gcd gives a primitive odd vector. Conversely all odd speeds give a common zero at the asserted time. If $\omega_i=\omega_0 n_i$ is primitive, $n_i(4\omega_0t/\pi)$ being integers for all $i$ implies $4\omega_0t/\pi\in\Z$ by B\'ezout; it must be positive and odd, proving minimality. This finite-time condition is stronger than half-point membership in an irrational orbit closure.
\end{proof}
\subsection{Weighted two-mode profile retained from v1}\label{sec:two}
In this subsection use dimensionless time $t=\omega_1 t_{\rm phys}$, ratio $r=\omega_2/\omega_1>0$, and budget two. Put $m=\min(w_1,w_2)$ and $W=w_1+w_2$. Then $F_2=m$ by Theorem~\ref{thm:fixed}, and the instantaneous announced risk is
\begin{equation}\label{eq:two}
b(t;r)=\min\{m,(W-w_1|\cos 2t|-w_2|\cos 2rt|)/2\}.
\end{equation}
The choices are either one complete pair or the larger coordinate in each pair. Write $B(T;r)=\max_{0\le t\le T} b(t;r)$, and $B_\infty(r)=\sup_{t\ge0}b(t;r)$.
\begin{theorem}[Frozen rational phase]\label{thm:twofrozen}
Let $r_0=p/q$ be a positive reduced fraction, $P_0=\pi q/2$, and replace $rt$ by $pt/q+s$ in \eqref{eq:two}, defining $b_s$. With $D(s)=\operatorname{dist}(2qs+\pi(p-q)/2,\pi\Z)$, the maximum over a frozen period is
\begin{equation}\label{eq:twofrozen}
H_2(s)=\min\left\{m,\frac{W-\min\{w_2\sin(D(s)/q),w_1\sin(D(s)/p)\}}{2}\right\}.
\end{equation}
\end{theorem}
\begin{proof}
On each zero-free cell the weighted sum of absolute cosines is concave, so its minimum on a period circle is attained at a cosine zero. At $2t=(2i+1)\pi/2$, the distance of $2pt/q+2s$ from a cosine zero, multiplied by $q$, is the minimum of the absolute values of $2qs+\pi(p-q)/2+\pi(pi-qj)$ over integers $j$. Over all $i,j$ the last integer ranges through $\Z$ by coprimality. A representative first-cosine zero exists in a period, so the least distance is $D(s)/q$. Reversing the roles yields $D(s)/p$. Both lie in $[0,\pi/2]$, where sine is increasing, giving the two branches and then clipping by $m$.
\end{proof}
\begin{corollary}[Arithmetic profile]\label{cor:twoprofile}
For irrational $r$ or reduced odd/odd $r=p/q$, $B_\infty(r)=m$. For opposite parity,
\begin{equation}\label{eq:twogap}
m-B_\infty(r)=\tfrac12\pos{\min\{w_2\sin(\pi/(2q)),w_1\sin(\pi/(2p))\}-|w_1-w_2|}.
\end{equation}
The discontinuities of $B_\infty$ are exactly the positive-gap ratios; for fixed unequal weights there are only finitely many such ratios.
\end{corollary}
\begin{proof}
For irrational ratios the two phases are dense; for rational ratios use \eqref{eq:twofrozen} at $s=0$, where $D=0$ or $\pi/2$ by parity. The gap is bounded by $\pi\max(w_1,w_2)/(4\max(p,q))$. Distinct reduced fractions approaching a fixed positive ratio have unbounded denominators or numerators in the sense that their maximum tends to infinity. This proves continuity at zero-gap points and discontinuity at positive-gap points by irrational approximation. For unequal weights the positivity condition forces $\max(p,q)<\pi\max(w_1,w_2)/(2|w_1-w_2|)$, giving finiteness.
\end{proof}
For unit weights at $r=2$, the risk is $1-1/(2\sqrt2)$ instead of the irrational value one. For $r=2$ and $w_1\ge w_2$ the gap is positive exactly when $w_1<2w_2$: the first sine branch gives the necessary inequality $w_1-w_2<w_2$, and this implies $w_1-w_2<w_1/\sqrt2$. For arbitrary weights, $B(T;r)$ is obtained by evaluating \eqref{eq:two} at $0,T$ and the zeros of either cosine inside the window, again by concavity and monotone clipping. Moreover $|B(T;r)-B(T;r')|\le w_2T|r-r'|$.
\begin{corollary}[Attaining the two-mode benchmark]\label{cor:twosat}
For unequal weights, the full-torus two-sensor benchmark $m$ is attained at a finite time iff $B_\infty(r)=m$. For equal weights this happens iff $r$ is reduced odd/odd, first at $t=q\pi/4$.
\end{corollary}
\begin{proof}
For rational ratios the risk is periodic, and hence its supremum is attained. For irrational ratios and unequal weights, phase density gives a finite time with $w_1|\cos 2t|+w_2|\cos 2rt|<|w_1-w_2|$, so clipping in \eqref{eq:two} gives equality. Equal weights require both cosine zeros, and Corollary~\ref{cor:finitebalance} applies.
\end{proof}
\begin{theorem}[Two-mode threshold law]\label{thm:twothreshold}
Let $r=r_0+\varepsilon>0$, $\mathcal H(u)=\max_{|s|\le u}H_2(s)$. For $T\ge P_0$,
\[0\le\mathcal H(|\varepsilon|T)-B(T;r)\le w_2 P_0|\varepsilon|.\]
If $p,q$ have opposite parity, $\mathcal H(u)$ is given by \eqref{eq:twofrozen} with $D$ replaced by $[\pi/2-2qu]_+$; otherwise $\mathcal H(u)=m$. For a level $H_2(0)<h<m$, put
\begin{align*}
D_h&=\max\{q\arcsin((W-2h)/w_2),p\arcsin((W-2h)/w_1)\},\\
u_h&=(\pi/2-D_h)/(2q).
\end{align*}
For all sufficiently small nonzero detunings the threshold time $T_h=\inf\{T:B(T;r)\ge h\}$ satisfies
\[u_h/|\varepsilon|\le T_h\le u_{h+w_2P_0|\varepsilon|}/|\varepsilon|,
\qquad T_h=u_h/|\varepsilon|+O(1).\]
\end{theorem}
\begin{proof}
The frozen function is even in $s$ by the distance formula and parity. The pointwise bound follows from freezing at $s=\varepsilon t$. Choose a maximizing slow phase in the drift interval; a length-$P_0$ interval inside $[0,T]$ containing its time contains a representative of the optimizing frozen time modulo $P_0$. The absolute-cosine Lipschitz estimate changes the risk by at most $w_2P_0|\varepsilon|$. The minimum distance $D$ over the symmetric interval is zero for odd/odd and $[\pi/2-2qu]_+$ otherwise. At an interior level as stated, both arcsine arguments are strictly between zero and one (since $h>H_2(0)$ and $h<m$), and $0<D_h<\pi/2$. Solving the minimum-of-sines inequality gives $u_h$. The inverse is locally Lipschitz at $h$ since the arguments stay below one. The pointwise upper bound on $B$ gives the lower threshold bound even for $T<P_0$. Evaluating at $u_{h+w_2P_0|\varepsilon|}/|\varepsilon|$ gives the upper bound for small detunings, when this level is interior and the time is at least $P_0$. The Lipschitz inverse yields the bounded remainder. The endpoint $h=m$ is not covered by this threshold law.
\end{proof}
In particular, for fixed $u>0$, $B(u/|\varepsilon|;r_0+\varepsilon)=\mathcal H(u)+O(|\varepsilon|)$. If $T\to\infty$ but $|\varepsilon|T\to0$, the limit is $H_2(0)$. For unit weights and opposite parity, $\mathcal H(u)=1-\tfrac12\sin([\pi/2-2qu]_+/\max(p,q))$. For unit weights, $p=2,q=1$ and $h=0.9$, $u_h=\pi/4-\arcsin(0.2)$, approximately $0.58404$. At $|\varepsilon|=10^{-3}$ the threshold bounds are approximately $584.04$ and $587.25$. Physical time divides the dimensionless time by $\omega_1$, so the leading term is proportional to $1/|\omega_2-(p/q)\omega_1|$.

\subsection{Multimode envelope}

Let $\omega_0>0$, $n_i$ be positive integers, $d_i\in\R$, and $\eta>0$ be known, with $\omega_i=n_i\omega_0+\eta d_i>0$. Write $P=\pi/(2\omega_0)$; the frozen squared-pair coefficients replace $\omega_i t$ by $n_i\omega_0 t+d_i s$. Let $H(s)$ denote the frozen maximum residual over one period, and $M(u)=\max_{0\le s\le u}H(s)$. The top-$k$ difference for general (not necessarily monotone) pair spread changes is bounded by the largest $\ell$ weighted absolute changes, using the maximizing subset for either spread. Thus the pointwise residual is Lipschitz in $s$ with constant $K=\sum_{i=1}^{\ell}(w_i|d_i|)_{(i)}$.
\begin{proposition}[Uniform envelope]\label{prop:env}
For $T\ge P$,
\[0\le M(\eta T)-B_k(T)\le\eta P K.\]
\end{proposition}
\begin{proof}
The upper bound on $B_k(T)$ is pointwise. Choose $t_*$ maximizing $H(\eta t)$ for $t\in[0,T]$. Take a length-$P$ interval inside $[0,T]$ containing $t_*$ and choose therein a representative of an optimizing frozen time modulo $P$. Its drift differs by at most $\eta P$. The Lipschitz bound gives the claim.
\end{proof}
\subsection{A partially detuned dyadic example}
Use $N=3$, $k=2$, $w_i=1$, $n=(1,2,4)$, $d=(0,0,1)$. Let $r=1/\sqrt2$, $\theta=2\omega_0t$, $P_*=2-r/2$, and $v_0=\pi/4$. For frozen drift $s$ the magnitudes are $c_1=|\cos\theta|$, $c_2=|\cos2\theta|$, $c_3=|\cos(4\theta+2s)|$. Let $S$ be their two largest sum, so risk is $2-S/2$.
\begin{theorem}[Envelope and actual recurrence]\label{thm:detune}
$M(u)<P_*$ for $0\le u<v_0$ and $M(u)=P_*$ for $u\ge v_0$. As $\delta\downarrow0$,
\[P_*-M(v_0-\delta)=\frac{2-r}{6}\delta+O(\delta^2).\]
For actual detuning let $\alpha=\eta/(2\omega_0)>0$. If $\alpha=p/q$ in lowest terms, actual finite saturation occurs iff $p,q$ are odd, first at $q\pi/(8\omega_0)$. Incompatible rational ratios have infinite-horizon risk strictly below $P_*$. Irrational ratios approach $P_*$ without attaining it. If in addition $|\alpha-p/q|\ge\kappa/q^2$ for all integers $p$ and $q\ge1$, with $\kappa>0$, then $P_*-B_2(T)=\Theta(T^{-1})$ for fixed detuning as $T\to\infty$.
\end{theorem}
\begin{proof}
Write $X=c_1$. Then $S\ge X+|2X^2-1|\ge r$ with equality in the second inequality only at $X=r$. On $[0,r]$ this follows by concavity and endpoints $1,r$; above $r$ the expression increases. Thus equality $S=r$ requires $c_1=r$, $c_2=c_3=0$, i.e. $\theta=\pi/4\bmod\pi/2$, $|\cos 2s|=0$. The first nonnegative frozen drift is $v_0$, giving the onset statement by compactness.

For $0\le s\le v_0$ put $e=S-r$. The inequality $X+|2X^2-1|-r\ge(\sqrt2-1)|X-r|$ follows by factoring. Hence $c_2,c_3\le(2+\sqrt2)e$, and $|\cos2s|\le c_3+2c_2\le3(2+\sqrt2)e$. Evaluating at $\theta=\pi/4$ also gives
\[
 \frac{\sin(2\delta)}{6(2+\sqrt2)}\le P_*-M(v_0-\delta)\le\frac{\sin(2\delta)}2.
\]
For the sharper local law, a frozen minimizing angle at $s=v_0-\delta$ has $e=O(\delta)$ and is $\theta=\theta_0+z$, $\theta_0=\pi/4\bmod\pi/2$, $z=O(\delta)$. Uniform expansions give $c_1=r\pm rz+O(z^2)$, $c_2=2|z|+O(|z|^3)$, $c_3=|4z-2\delta|+O(\delta^3)$. The largest is $c_1$, so $e\ge-r|z|+\max(2|z|,|4z-2\delta|)-O(\delta^2)$. The piecewise-affine expression after dividing by $\delta$ has breakpoints $0,1/3,1$ in $z/\delta$, minimum $(2-r)/3$ at $1/3$. The witness $\theta=\pi/4+\delta/3$ attains this first-order coefficient. For the running envelope the optimizing drift has deficit $\delta'\ge\delta$ with $\delta'=O(\delta)$ by the sine lower bound; the frozen estimate gives the same leading term with $O(\delta^2)$ remainder.

In the actual trajectory the equality times for $c_1=r,c_2=0$ are $t_j=(2j+1)\pi/(8\omega_0)$, $j\ge0$. There $c_3=|\cos(\pi\alpha(j+1/2))|$. Thus equality occurs iff $\alpha(2j+1)$ is odd integer, proving the rational classification; a common period makes the incompatible rational maximum strict. For irrational $\alpha$, set $m=\lfloor4\omega_0T/\pi+1/2\rfloor\ge1$. Dirichlet's pigeonhole argument gives a reduced $p/q$ with $q\le m$ and $|q\alpha-p|\le1/m$. The grid $jp/q$ for $0\le j<q$ approximates the target $1/2-\alpha/2$ within $1/(2q)$, with additional drift error at most $1/m$. Hence
\[0\le P_*-B_2(T)\le\tfrac\pi2\bigl(1/(2q)+1/m\bigr).\]
The reduced denominators tend to infinity: a bounded subsequence would give a fixed rational approximant converging to irrational $\alpha$. Under the stated Diophantine assumption, $\kappa/q\le |q\alpha-p|\le1/m$, hence $q\ge\kappa m$. This proves convergence and the conditional upper rate.

For the lower rate, at any actual time let $\theta_0=(2j+1)\pi/4$ be the nearest such nonnegative angle. Then $|\theta-\theta_0|\le\pi c_2/4$ by the sine chord bound. With $\epsilon=\eta/\omega_0$,
\[|\cos(\epsilon\theta_0)|\le c_3+(4+\epsilon)|\theta-\theta_0|\le C_\epsilon e,\quad C_\epsilon=(2+\sqrt2)(1+(4+\epsilon)\pi/4).\]
For any $l\in\Z$, the distance to $l+1/2$ is $(2j+1)|\alpha-(2l+1)/(2j+1)|/2\ge\kappa/(2(2j+1))$. Thus $\operatorname{dist}(\alpha(j+1/2),1/2+\Z)\ge\kappa/(2(2j+1))$. The sine chord gives $|\cos(\epsilon\theta_0)|\ge\kappa/(2j+1)$. Since $2j+1\le8\omega_0T/\pi+1$, every time in $[0,T]$ has deficit at least $\kappa/[2C_\epsilon(8\omega_0T/\pi+1)]$. This proves the lower rate. Constants are not uniform in detuning, and no rate is asserted for all irrational ratios.
\end{proof}
\section{Scope and reproducibility}
The contribution candidates are the specific weighted fixed-library formula, its gain split, rank-one scalar decision, the explicit one-parameter weight diagram, and the scoped time-dependent results. The underlying optimal recovery, top-$k$ hinge representation, ordinary Lonely Runner distance/parity, convex polyhedral reductions, standard algebraic projection, and trigonometric averaging are not asserted as new. The selected literature screen (including functional observability \cite{zhang} and trigonometric extremal problems \cite{belov,ash}) is not exhaustive; priority remains open. A fixed initial coordinate library is not general sensor placement, local sensing, stochastic measurement, or nonlinear dynamics. No empirical result is claimed.

The S11 archive binds the S10 parent and includes an exact rational cross-check of 118 rank-one trial decisions (7 settings, dimensions two through four in cap variables), using the original subset polytope rather than the scalar threshold partition; its algebraic angle checker is reused from S06. The shifted common-frequency counterexample is also checked over all 64 masks by exact squared phasor magnitudes. These finite checks do not replace proofs. The S12 archive additionally includes the original v1 PDF, a theorem-by-theorem preservation matrix, and exact finite residue and polynomial checks of the restored statements. The native v1 TeX/source archive is not recovered. The substantive mathematical statements of v1 are reintegrated, not its original layout or figure. The S13 archive rechecks the cap inequalities against the original sorted coefficient sums for 19 rational weights and a rational cap grid, and certifies explicit actual-time witnesses for 20 weight/budget combinations. These are finite consistency and feasibility checks, not proofs of the universal exclusion claims. The S14 archive gives an independent direct zero-gap cap check, modular-inverse witnesses using quadratic rational approximants, and a finite rational check of the norm inequality. The bounds on first attainment are analytic and do not follow merely from these finite tests. The S15 archive audits the continuous-time projection inequalities and certifies the first qualifying integer and half-integer samples for twelve rational margins using outward rational trigonometric bounds. The narrower continuous-time brackets use Proposition~\ref{prop:projection}, not a numerical search of all real times. The S16 audit independently recomputes the sample decisions for seventeen rational margins (including five new margins), using a squared-magnitude criterion for half-integer samples and a different rational enclosure of $\pi$. All 24 previous first-sample records and projected brackets agree exactly. Only the 34 discrete first samples and associated analytic brackets are certified; the proof of continuous projection is analytic.

\noindent\textbf{AI-use disclosure.} OpenAI ChatGPT was used extensively for mathematical development, manuscript drafting and finite checks. The manuscript is primarily AI-generated. The extent of human checking and understanding is to be declared separately in the repository metadata. External review and formal verification remain open. No experimental validation or priority claim is made.


\begin{thebibliography}{99}\small
\bibitem{v1} A. Sadahiro, \emph{Arithmetic Prediction Limits for Harmonic Modes under Initial Coordinate Budgets}, Hexagon, version 1 (2026), \url{https://hexagonmath.org/2612.01025v1}.
\bibitem{foucart} S. Foucart and C. Liao, Radius of information for two intersected centered hyperellipsoids and implications in optimal recovery from inaccurate data, \emph{J. Complexity} (2024), 101841. \href{https://doi.org/10.1016/j.jco.2024.101841}{doi:10.1016/j.jco.2024.101841}.
\bibitem{zhang} Y. Zhang, T. Fernando, M. Darouach, Functional observability, structural functional observability, and optimal sensor placement, \emph{IEEE Trans. Automat. Control} 70 (2025), 1592--1607.
\bibitem{giri} V. Giri and N. Kravitz, The structure of Lonely Runner spectra, \emph{Math. Proc. Cambridge Philos. Soc.} 180 (2026), 343--361, especially Section 2.1.
\bibitem{jain} V. Jain and N. Kravitz, Relative Lonely Runner spectra, \emph{Combinatorial Theory} 6(1) (2026), article 1.
\bibitem{beck} M. Beck, S. Ho\c{s}ten, M. Schymura, Lonely Runner polyhedra, \emph{INTEGERS} 19 (2019), A29.
\bibitem{trakul} T. Trakulthongchai, Arithmetic structure of Lonely Runner spectra, arXiv:2611.38398v1 (2026), \url{https://arxiv.org/abs/2611.38398}.
\bibitem{erb} W. Erb, Lissajous curves, University of Padua, \url{https://www.math.unipd.it/~erb/} (background reference retained from v1).
\bibitem{vafaee} R. Vafaee and M. Siami, Real-time sensor selection for time-varying networks with guaranteed performance, \emph{Automatica} 163 (2024), 111550.
\bibitem{beckev} M. Beck and S. Everett, Lonely Runner Relations, arXiv:2609.06259v3 (2026), preprint.
\bibitem{ogry} W. Ogryczak and A. Tamir, Minimizing the sum of the $k$ largest functions in linear time, \emph{Inform. Process. Lett.} 85 (2003), 117--122. \href{https://doi.org/10.1016/S0020-0190(02)00370-8}{doi:10.1016/S0020-0190(02)00370-8}.
\bibitem{belov} A. S. Belov, On an extremal problem on the minimum of a trigonometric polynomial, \emph{Russian Acad. Sci. Izv. Math.} 43 (1994), 593--606.
\bibitem{ash} J. M. Ash and M. Ganzburg, An extremal problem for trigonometric polynomials, \emph{Proc. Amer. Math. Soc.} 127 (1999), 211--216.
\bibitem{kim} D. H. Kim, The shrinking target property of irrational rotations, \emph{Nonlinearity} 20 (2007), 1637--1643. \href{https://doi.org/10.1088/0951-7715/20/7/006}{doi:10.1088/0951-7715/20/7/006}.
\bibitem{paudel} B. Paudel and C. Pinner, Lower bounds on the largest inhomogeneous approximation constant, \emph{Uniform Distribution Theory} 18 (2023), \href{https://doi.org/10.2478/udt-2023-0015}{doi:10.2478/udt-2023-0015}.
\end{thebibliography}
\end{document}